\documentclass{amsart}

\usepackage{amsmath, amssymb,epsfig, verbatim}
\usepackage{graphicx}
\usepackage{epic}
\usepackage{tikz}
\usepackage{float,needspace}
\usetikzlibrary{calc}
\usepackage{url}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\numberwithin{equation}{section}

\newcommand{\QQ}{\mathbf Q}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\RR}{\mathbf R}
\newcommand{\CC}{\mathbf C}
\newcommand{\CP}{\mathbf{CP}}

\begin{document}

\title{On the cornered-folded sum of $4$-manifolds}
\author{Zolt\'an Szab\'o}
\address{Department of Mathematics, Princeton University,
Princeton, NJ 08544}
\email{szabo@math.princeton.edu}
\date{\today}

\begin{abstract}
The paper studies a generalization of the symplectic sum, the cornered-folded
sum. We are interested in the choices involved in the gluing, the
resulting smooth $4$-manifolds and the question of when the gluing can
be carried out in the symplectic category. Several examples are
discussed.
\end{abstract}

\maketitle

\section{Introduction}

Recently Peter Kronheimer \cite{Kronheimer} gave a construction of an
exotic symplectic $S^2\times S^2$. A similar construction gave an
exotic symplectic $\CP^2\#\overline{\CP}^{\,2}$, see \cite{SzaboOdd}.
In both cases one starts with two copies of the same compact
$4$-manifold with boundary.

The gluing construction used in these two examples first appeared in
the work of Claude and Levent Alp\"oge \cite{CA} on the smooth
four-dimensional Poincar\'e conjecture. Following \cite{SzaboOdd}, we call
this construction the \emph{cornered-folded sum}. For simplicity we
will refer to the particular gluing of Claude and Levent Alp\"oge as
Claude's construction. The main purpose of this paper is to
explain this construction in some detail and to experiment with it.
We would like to understand how flexible it is and what other smooth
$4$-manifolds one can construct using it.

Take two compact $4$-manifolds with boundary. Decompose each
boundary along a collection
of disjoint tori into smaller $3$-manifolds. We would like to glue these
pieces together to obtain a closed $4$-manifold. An interesting feature
of the construction is that we are also allowed to glue two pieces
belonging to the boundary of the same $4$-manifold.

The starting point of Claude's construction is a configuration
of four lines in
$(\CC-\{0\})\times\CP^1$. The boundary of a regular neighborhood of
the corresponding six curves in $\CP^1\times\CP^1$ fibers over
the circle with fiber a surface
of genus five, and its monodromy is a product of Dehn twists along
twelve disjoint simple closed curves. Cutting along the corresponding
twelve tori gives eight copies of the product of a pair of pants with
a circle. We first study the gluing of these pieces in the smooth
category.

We are also interested in the question of when these gluings can be
carried out in the symplectic category. There are several generalizations
of the symplectic sum of Gompf \cite{Gompf}. Perhaps the constructions
closest to those studied in this paper are the three-fold sum of Symington
\cite{Symington,SymingtonRB} and the pinwheel surgery of Fintushel
and Stern \cite{FS}. See also \cite{MW,MS,FTMZ,BaykurBroken,BaykurSmall}.

For the reader's benefit the paper gives a self-contained argument
for the existence of symplectic structures in these two examples.
The proof uses ideas of Gompf and Symington, together with the
observation that the additional Dehn twist in Claude's construction
amounts to a Luttinger surgery \cite{Luttinger,ADK}.

Finally we experiment with a different configuration consisting of
six elliptic curves. The resulting
symplectic $4$-manifold has $b_1=0$, $b_2^+=3$, $b_2^-=2$ and admits
no complex structure.

\medskip
\noindent{\bf Acknowledgments.} I would like to thank Peter Kronheimer,
Ciprian Manolescu, Tomasz Mrowka, Peter Ozsv\'ath, Andr\'as Stipsicz
and \.Inan\c{c} Baykur for helpful discussions. This work was partially
supported by the Simons Collaboration Grant on New Structures in
Low-Dimensional Topology [SFI-MPS-LDT-00014760-14, Z.S.].

\medskip
\noindent{\bf Statement on the use of AI.} ChatGPT was used extensively
in the preparation of this paper, both in the mathematical discussions
and in the writing of the manuscript. In particular, it was very helpful
in experimenting with different gluings, working out examples and
simplifying some of the arguments. The figures were also prepared with
the help of ChatGPT. Claude was also used to check some of the
arguments in the paper.

\section{The complement of six lines}\label{sec:six-lines}

Let $u,v$ be affine coordinates on the two factors of $\CP^1\times\CP^1$.
Consider the six curves
\[
\begin{array}{lll}
V_0:\ u=0, & L_+:\ v=u+1, & M_+:\ v=-u+1,\\
V_\infty:\ u=\infty, & L_-:\ v=u-1, & M_-:\ v=-u-1.
\end{array}
\]
Let $D$ denote their union. Let $K$ be the complement of the interior
of a sufficiently small smooth neighborhood $N_\epsilon(D)$ of $D$.
Put $Y=\partial K$ and consider the function
\[
f(u,v)=u\frac{(u+1)^2-v^2}{(u-1)^2-v^2}.
\]

We will use $f$ to describe a fibration of $Y$ over $S^1$.

\Needspace{6\baselineskip}
Take small disjoint balls of radius $\delta$ around the five
intersection points, with $\epsilon$ much smaller than $\delta$.
Choose $N_\epsilon(D)$ so that $Y$ meets each boundary sphere
transversely along the boundary of a tubular neighborhood of the link
of the intersection point. These tori cut $Y$ into pieces.
The double points $(\pm1,0)$
each give $T^2\times[0,1]$ and the triple points $(0,\pm1)$ each give
$P\times S^1$, where $P$ is a pair of pants. At $(\infty,\infty)$
five curves meet. Here $L_+$ and $L_-$ are tangent, as are $M_+$ and
$M_-$.

\enlargethispage{-3\baselineskip}
Blow up $(\infty,\infty)$ and blow down the proper transform of
$V_\infty$. Denote the exceptional sphere of the blowup by $I$.
These operations leave $K$ unchanged up to diffeomorphism.

We obtain $\CP^2$ blown up at one point. The exceptional sphere is
the proper transform of $v=\infty$. The four lines $L_\pm,M_\pm$
form a quadrilateral with diagonals $V_0$ and $I$.

\section{A more symmetric model}\label{sec:symmetric}

Let $[X:Y:Z]$ be homogeneous coordinates on $\CP^2$. Consider the
following six lines:
\[
\begin{array}{lll}
V_0:\ X=0, & L_+:\ Y=0, & M_+:\ Y=X,\\
I:\ Z=0, & L_-:\ Y=Z, & M_-:\ Y=X+Z.
\end{array}
\]
The four triple points are
\[
\begin{array}{ll}
p_0=[0:0:1], & p_1=[1:1:0],\\
p_2=[0:1:1], & p_3=[1:0:0].
\end{array}
\]
Blow up these four points and the double point $o=[0:1:0]$.

Denote the exceptional spheres over $p_0,p_1,p_2,p_3$ by
$E_+,F_-,E_-,F_+$, respectively. We use the same notation for the six
lines and their proper transforms. Deleting a neighborhood of these
ten curves gives $K$ \cite[Section~2]{SzaboOdd}. The exceptional sphere
over $o$ is the proper transform of $v=\infty$ in
Section~\ref{sec:six-lines} and is not part of the divisor.

Choose tubular neighborhoods of the ten spheres. Near an intersection
point choose complex coordinates $z_1,z_2$ so that the two spheres are
given by $z_1=0$ and $z_2=0$. We choose the tubular neighborhoods to
agree with these coordinates near the intersection points.

Fix a sufficiently small $\epsilon>0$ and delete the open normal disk
bundles of radius $\epsilon$. The resulting manifold $K$ has corners.
Near an intersection point it is given by
\[
|z_1|\geq\epsilon,\qquad |z_2|\geq\epsilon.
\]
The two faces of $Y=\partial K$ meet along the torus
\[
|z_1|=|z_2|=\epsilon.
\]

Each face is a normal circle bundle over a sphere with small disks
deleted around its intersection points. Thus eight of the faces are
copies of $P\times S^1$, while the two faces corresponding to $V_0$
and $I$ are copies of $T^2\times[0,1]$.

Under the change of coordinates
\[
u=\frac{X}{Z},\qquad v=\frac{X+Z-2Y}{Z},
\]
the function $f$ of Section~\ref{sec:six-lines} becomes
\[
f=\frac{XY(Y-X-Z)}{Z(Y-X)(Y-Z)}.
\]

At $p_0$ and $p_2$ the numerator vanishes to order two and the
denominator to order one. At $p_1$ and $p_3$ the opposite holds.
At $o$ both vanish to order one. Thus
\[
\operatorname{div}(f)=V_0+L_++M_-+E_++E_-
-I-L_--M_+-F_+-F_-.
\]

\begin{proposition}\label{prop:monodromy}
The map
\[
\frac{f}{|f|}:Y\longrightarrow S^1
\]
is a fibration with fiber a closed surface of genus five. Its monodromy
is a product of Dehn twists along twelve disjoint simple closed curves
with exponents
\[
\underbrace{1,\ldots,1}_{4},\qquad
\underbrace{-1,\ldots,-1}_{6},\qquad -2,-2,
\]
as shown in Figure~\ref{fig:twists}.
\end{proposition}

\begin{proof}
Let $a$ be the degree of $f/|f|$ on a positively oriented normal
circle to one of the ten spheres.
Away from the intersection points, in a normal coordinate
$z=\epsilon e^{it}$ we have
\[
\frac{\partial}{\partial t}\arg f=a+O(\epsilon).
\]
Near an intersection point we can choose coordinates so that
\[
f=z_1^a z_2^b,\qquad a,b\in\{1,-1\}.
\]
Thus for sufficiently small $\epsilon$ the restriction of $f/|f|$
to each normal circle is a diffeomorphism. This gives a fibration of
$Y$ over $S^1$. The fiber is obtained by joining eight pairs of pants
by annuli and hence has genus five.

Let $N$ denote the plumbed neighborhood of the ten spheres. We orient
$Y$ as $\partial K=-\partial N$.

To see the sign of the Dehn twist at an intersection point, put
\[
\varphi=\arg f,\qquad \theta=a\arg z_2,\qquad
\theta'=b\arg z_1.
\]
Then $\theta+\theta'=ab\varphi$. On the annulus in the fiber let
$s$ increase from the face $|z_1|=\epsilon$ to the face
$|z_2|=\epsilon$. The fiber orientation is given by $ds\wedge d\theta$.
Keeping $\theta$ fixed at the first end and $\theta'$ fixed at the
second, we get the return map
\[
(s,\theta)\longmapsto(s,\theta+2\pi ab\,\lambda(s)),
\]
where $\lambda$ increases from zero to one and is constant near the
ends. Thus the exponent is $-ab$. Two zeros or two poles give a
left-handed twist, while a zero and a pole give a right-handed twist.

The fourteen intersection points give fourteen Dehn twists, as shown
in Figure~\ref{fig:fourteen}.

\begin{figure}[H]
\centering
\definecolor{low}{RGB}{98,133,140}
\definecolor{mid}{RGB}{187,207,202}
\definecolor{high}{RGB}{240,247,231}
\definecolor{ink}{RGB}{22,72,83}
\definecolor{righttwist}{RGB}{38,88,153}
\definecolor{lefttwist}{RGB}{165,65,24}
\begin{tikzpicture}
  \coordinate (Ep) at (-5,2.36);
  \coordinate (Em) at (-5,-2.36);
  \coordinate (Lp) at (5,2.36);
  \coordinate (Mm) at (5,-2.36);
  \coordinate (Mp) at (-1.72,1.02);
  \coordinate (Lm) at (-1.72,-1.02);
  \coordinate (Fm) at (1.72,1.02);
  \coordinate (Fp) at (1.72,-1.02);
  \newcommand{\Tube}[2]{%
    \path let \p1=($(#2)-(#1)$), \n1={veclen(\x1,\y1)},
              \n2={atan2(\y1,\x1)} in
      [shift={(#1)},rotate=\n2]
      [shade,bottom color=low,top color=mid,middle color=high,shading angle=\n2]
      (0,-.275) rectangle (\n1,.275);
  }
  \Tube{Ep}{Lp} \Tube{Em}{Mm} \Tube{Em}{Ep} \Tube{Mm}{Lp}
  \Tube{Lm}{Mp} \Tube{Fp}{Fm} \Tube{Mp}{Fm} \Tube{Lm}{Fp}
  \Tube{Ep}{Mp} \Tube{Em}{Lm} \Tube{Fm}{Mm}
  \draw[low!80,line width=16.8pt] (Fp)--(Lp);
  \Tube{Fp}{Lp}
  \foreach \p/\name in {Ep/E_+,Em/E_-,Lp/L_+,Mm/M_-,
                         Mp/M_+,Lm/L_-,Fm/F_-,Fp/F_+}{
    \shade[bottom color=low,top color=mid,middle color=high,shading angle=26,draw=low!70,line width=.35pt] (\p) circle (.45);
    \node[text=ink] at (\p) {$\name$};
  }
  \newcommand{\TwistRing}[5]{%
    \path (#1)--(#2) coordinate[pos=#3] (cuff);
    \begin{scope}[shift={(cuff)},rotate=#4]
      \draw[#5,thin,densely dotted] (0,.275)
        arc[start angle=90,end angle=270,x radius=.105,y radius=.275];
      \draw[#5,line width=1.15pt] (0,-.275)
        arc[start angle=-90,end angle=90,x radius=.105,y radius=.275];
    \end{scope}
  }
  \TwistRing{Ep}{Lp}{.46}{0}{lefttwist}
  \TwistRing{Em}{Mm}{.48}{180}{lefttwist}
  \TwistRing{Em}{Ep}{.32}{90}{lefttwist}
  \TwistRing{Em}{Ep}{.68}{90}{lefttwist}
  \TwistRing{Mm}{Lp}{.50}{-90}{lefttwist}
  \TwistRing{Mp}{Fm}{.47}{0}{lefttwist}
  \TwistRing{Lm}{Fp}{.53}{180}{lefttwist}
  \TwistRing{Lm}{Mp}{.50}{90}{lefttwist}
  \TwistRing{Fp}{Fm}{.32}{-90}{lefttwist}
  \TwistRing{Fp}{Fm}{.68}{-90}{lefttwist}
  \TwistRing{Ep}{Mp}{.45}{-22.22}{righttwist}
  \TwistRing{Em}{Lm}{.45}{22.22}{righttwist}
  \TwistRing{Fp}{Lp}{.76}{223}{righttwist}
  \TwistRing{Fm}{Mm}{.76}{137}{righttwist}
  \foreach \x/\y in {-3.81/1.18,-3.81/-1.18,4.35/.98,4.35/-.98}
    \node[text=righttwist] at (\x,\y) {$+1$};
  \foreach \x/\y in {-.4/2.89,-.2/-2.89,5.55/0,-.1/1.55,.1/-1.55,-1.12/0}
    \node[text=lefttwist] at (\x,\y) {$-1$};
  \node[text=ink,inner sep=0pt] at (-5,0) {$V_0$};
  \node[text=ink,inner sep=0pt] at (1.72,0) {$I$};
  \foreach \x/\y in {-5.57/.8496,-5.57/-.8496,1.12/.3672,1.12/-.3672}
    \node[text=lefttwist] at (\x,\y) {$-1$};
\end{tikzpicture}
\caption{The fourteen Dehn twists on the genus-five fiber.}
\label{fig:fourteen}
\end{figure}

Divide each of the annuli corresponding to $V_0$ and $I$ in half
and add the halves to the neighboring pairs of pants. The two
left-handed Dehn twists on each annulus are along isotopic curves.
This gives the two exponents $-2$ in Figure~\ref{fig:twists}.

\begin{figure}[H]
\centering
\definecolor{low}{RGB}{98,133,140}
\definecolor{mid}{RGB}{187,207,202}
\definecolor{high}{RGB}{240,247,231}
\definecolor{ink}{RGB}{22,72,83}
\definecolor{righttwist}{RGB}{38,88,153}
\definecolor{lefttwist}{RGB}{165,65,24}
\begin{tikzpicture}
  \coordinate (Ep) at (-5,2.20);
  \coordinate (Em) at (-5,-2.20);
  \coordinate (Lp) at (5,2.20);
  \coordinate (Mm) at (5,-2.20);
  \coordinate (Mp) at (-1.72,.86);
  \coordinate (Lm) at (-1.72,-.86);
  \coordinate (Fm) at (1.72,.86);
  \coordinate (Fp) at (1.72,-.86);
  \newcommand{\Tube}[2]{%
    \path let \p1=($(#2)-(#1)$), \n1={veclen(\x1,\y1)},
              \n2={atan2(\y1,\x1)} in
      [shift={(#1)},rotate=\n2]
      [shade,bottom color=low,top color=mid,middle color=high,shading angle=\n2]
      (0,-.275) rectangle (\n1,.275);
  }
  \Tube{Ep}{Lp} \Tube{Em}{Mm} \Tube{Em}{Ep} \Tube{Mm}{Lp}
  \Tube{Lm}{Mp} \Tube{Fp}{Fm} \Tube{Mp}{Fm} \Tube{Lm}{Fp}
  \Tube{Ep}{Mp} \Tube{Em}{Lm} \Tube{Fm}{Mm}
  \draw[low!80,line width=16.8pt] (Fp)--(Lp);
  \Tube{Fp}{Lp}
  \foreach \p/\name in {Ep/E_+,Em/E_-,Lp/L_+,Mm/M_-,
                         Mp/M_+,Lm/L_-,Fm/F_-,Fp/F_+}{
    \shade[bottom color=low,top color=mid,middle color=high,shading angle=26,draw=low!70,line width=.35pt] (\p) circle (.45);
    \node[text=ink] at (\p) {$\name$};
  }
  \newcommand{\TwistRing}[5]{%
    \path (#1)--(#2) coordinate[pos=#3] (cuff);
    \begin{scope}[shift={(cuff)},rotate=#4]
      \draw[#5,thin,densely dotted] (0,.275)
        arc[start angle=90,end angle=270,x radius=.105,y radius=.275];
      \draw[#5,line width=1.15pt] (0,-.275)
        arc[start angle=-90,end angle=90,x radius=.105,y radius=.275];
    \end{scope}
  }
  \TwistRing{Ep}{Lp}{.46}{0}{lefttwist}
  \TwistRing{Em}{Mm}{.48}{180}{lefttwist}
  \TwistRing{Em}{Ep}{.49}{90}{lefttwist}
  \TwistRing{Mm}{Lp}{.50}{-90}{lefttwist}
  \TwistRing{Mp}{Fm}{.47}{0}{lefttwist}
  \TwistRing{Lm}{Fp}{.53}{180}{lefttwist}
  \TwistRing{Lm}{Mp}{.50}{90}{lefttwist}
  \TwistRing{Fp}{Fm}{.50}{-90}{lefttwist}
  \TwistRing{Ep}{Mp}{.45}{-22.22}{righttwist}
  \TwistRing{Em}{Lm}{.45}{22.22}{righttwist}
  \TwistRing{Fp}{Lp}{.76}{223}{righttwist}
  \TwistRing{Fm}{Mm}{.76}{137}{righttwist}
  \foreach \x/\y in {-3.81/1.02,-3.81/-1.02,4.47/1.03,4.47/-1.03}
    \node[text=righttwist] at (\x,\y) {$+1$};
  \foreach \x/\y in {-.4/2.73,-.2/-2.73,5.55/0,-.1/1.39,.1/-1.39,-1.12/0}
    \node[text=lefttwist] at (\x,\y) {$-1$};
  \node[text=lefttwist] at (-5.57,0) {$-2$};
  \node[text=lefttwist] at (1.12,0) {$-2$};
\end{tikzpicture}
\caption{The genus-five fiber and the Dehn twist exponents.}
\label{fig:twists}
\end{figure}
\end{proof}

We denote the eight pieces of $Y$ corresponding to Figure~\ref{fig:twists}
by $B(E_\pm)$, $B(F_\pm)$, $B(L_\pm)$ and $B(M_\pm)$.

\section{The topological setup}\label{sec:topological}

For the gluing constructions that follow it will be useful to have an
explicit description of $Y=\partial K$. Recall that $Y$ is the union
of eight copies of the product of a pair of pants with a circle. We
will choose parametrizations of these pieces so that the gluing
maps along the twelve tori are affine maps with integral linear parts.

\subsection{The standard piece}\label{sec:standard-piece}

Fix $0<r<\pi/3$. Let $P$ be the pair of pants obtained from the unit
sphere $S^2$ by deleting the open geodesic disks of radius $r$ centered
at the three points on the equator
\[
(1,0,0),\qquad
\left(-\frac12,\frac{\sqrt{3}}2,0\right),\qquad
\left(-\frac12,-\frac{\sqrt{3}}2,0\right).
\]
We label the three boundary circles of $P$ by $0,1,\infty$, in the
order of the centers given above.

The equator intersects $P$ in three arcs, which we call the real arcs
of $P$. We order the boundary circles cyclically as $0,1,\infty$.
On each circle we mark the endpoint of the real arc joining it to
the next circle in this order.

On each boundary circle we take $\theta=0$ at the marked point and
measure $\theta$ using the boundary orientation of the deleted disk.

Our standard piece is $B=P\times S^1$, where $\varphi$ denotes the
angle on the second factor.

\begin{figure}[H]
\centering
\definecolor{ink}{RGB}{21,52,66}
\definecolor{hull}{RGB}{150,178,186}
\definecolor{light}{RGB}{242,247,239}
\definecolor{shadow}{RGB}{7,22,33}
\definecolor{signal}{RGB}{251,178,73}
\definecolor{accent}{RGB}{171,54,16}
\pgfdeclareradialshading{globe}{\pgfpoint{-8bp}{10bp}}{%
  color(0bp)=(light); color(10bp)=(light!66!hull);
  color(18bp)=(hull); color(25bp)=(hull!54!ink);
  color(32bp)=(ink); color(50bp)=(shadow)}
\begin{tikzpicture}[scale=2.24,line join=round]
  \pgfmathsetmacro{\sb}{sin(14)}
  \pgfmathsetmacro{\cb}{cos(14)}
  \def\radP{24}
  \newcommand{\ptP}[2]{({cos(#1)*sin(#2)},{\cb*sin(#1)-\sb*cos(#1)*cos(#2)})}
  \newcommand{\parallelP}[3]{%
    \draw[#3] \ptP{#1}{-90-#2}
      arc[start angle={-180-#2},end angle=#2,
          x radius={cos(#1)},y radius={\sb*cos(#1)}];}
  \newcommand{\Globe}{%
    \shade[shading=globe] (0,0) circle (1);
    \begin{scope}
      \clip (0,0) circle (1);
      \parallelP{0}{0}{shadow,line width=10.1pt}
      \parallelP{0}{0}{hull!35!ink,line width=8.9pt}
      \parallelP{0}{0}{shadow,line width=5.0pt}
      \foreach \lng in {-87,-81,...,87}{
        \draw[shadow!86!black,line width=.67pt]
           \ptP{-4.3}{\lng} -- \ptP{-2}{\lng} \ptP{2}{\lng} -- \ptP{4.3}{\lng};
        \draw[light,opacity=.63,line width=.36pt]
           \ptP{-4.2}{\lng+1} -- \ptP{-2.2}{\lng+1};
      }
      \foreach \lng in {-73,-55,-49,-19,-13,5,23,41,47,71}{
        \draw[hull!75!light,line width=.64pt]
             \ptP{-2.9}{\lng} -- \ptP{-2.9}{\lng+3};
        \draw[shadow,line width=.84pt]
             \ptP{3.3}{\lng+1} -- \ptP{3.3}{\lng+5};
      }
      \foreach \lng in {-62,-60,-39,-23,-8,-6,-4,14,16,35,37,56,58,60}{
        \draw[light,line width=.57pt] \ptP{2.9}{\lng} -- \ptP{2.9}{\lng+.92};
      }
      \parallelP{3.95}{0}{ink,line width=.85pt}
      \parallelP{4.65}{0}{light,line width=.46pt}
      \parallelP{-3.9}{0}{hull,line width=.68pt}
      \parallelP{-4.8}{0}{light,line width=.53pt}
      \parallelP{0}{0}{signal!28!shadow,line width=1.72pt}
      \parallelP{0}{0}{signal,line width=.82pt}
    \end{scope}
    \draw[ink,line width=.64pt] (0,0) circle (1);
  }
  \newcommand{\Opening}[3]{%
    \begin{scope}[shift={({cos(\radP)*sin(#1)},{-\sb*cos(\radP)*cos(#1)})}]
      \begin{scope}[cm={cos(#1),\sb*sin(#1),0,\cb,(0,0)}]
        \draw[white,line width=1.95pt] (0,0) circle ({sin(\radP)});
        \shade[top color=shadow,middle color=ink!74!hull,
               bottom color=light!87!hull,shading angle=10]
               (0,0) circle ({sin(\radP)});
        \draw[ink,line width=.83pt] (0,0) circle ({sin(\radP)});
        \draw[white,line width=1.8pt]
          (#2:{sin(\radP)}) arc (#2:{#2+56}:{sin(\radP)});
        \draw[accent,-stealth,line width=1.00pt]
          (#2:{sin(\radP)}) arc (#2:{#2+64}:{sin(\radP)});
        \coordinate (markP) at (#2:{sin(\radP)});
        \coordinate (otherP) at ({#2+180}:{sin(\radP)});
      \end{scope}
      \filldraw[fill=accent,draw=white,line width=.54pt] (markP) circle [radius=.038];
      \fill[white] (otherP) circle [radius=.042];
      \draw[accent,line width=.91pt] (otherP) circle [radius=.031];
      \node[white] at (0,.057) {$#3$};
    \end{scope}
  }
  \Globe \Opening{0}{0}{0}
  \node[accent] at (.395,.13) {$\theta$};
  \begin{scope}[shift={(2.42,0)}]
    \Globe \Opening{-60}{0}{1} \Opening{60}{0}{\infty}
  \end{scope}
\end{tikzpicture}
\par\medskip
\caption{Two views of $P$. The gold lines trace the three real arcs.
The solid red dots mark $\theta=0$ and the open red circles mark
$\theta=\pi$. The arrows indicate the direction of increasing $\theta$.}
\label{fig:pants}
\end{figure}

Let $\rho:P\to P$ denote reflection across the equator. We equip
$B=P\times S^1$ with the involution
\[
\tau(p,z)=(\rho(p),\overline z).
\]
On each boundary torus the
involution is given by
\[
(\theta,\varphi)\longmapsto(-\theta,-\varphi).
\]

The mapping class group of a pair of pants relative to its boundary
is $\mathbb Z^3$, generated by the three boundary Dehn twists.
Requiring that corresponding real arcs are mapped to each other
removes this ambiguity, since the three arcs cut $P$ into two disks.

\subsection{A model for $Y$}\label{sec:model-y}

We construct a model $Y_0$ of $Y$ by gluing together eight
copies of $B$, labeled by $E_\pm,F_\pm,L_\pm,M_\pm$. In the following
table we indicate for each boundary circle the piece to which it is glued.
\[
\begin{array}{c|ccc}
 &0&1&\infty\\ \hline
E_+&L_+&E_-&M_+\\
E_-&M_-&E_+&L_-\\
F_+&L_-&F_-&L_+\\
F_-&M_+&F_+&M_-\\
L_+&F_+&M_-&E_+\\
L_-&E_-&M_+&F_+\\
M_+&E_+&L_-&F_-\\
M_-&F_-&L_+&E_-
\end{array}
\]

Let $k$ denote the integer associated to the corresponding circle in
Figure~\ref{fig:twists}. We glue the two boundary tori by the map
\[
(\theta,\varphi)\longmapsto(-\theta-k\varphi+\delta,\varphi),
\]
where
\[
\delta=
\begin{cases}
\pi&\text{where }L_-\text{ or }M_+\text{ meets an exceptional sphere},\\
\pi&\text{at the common torus of }L_+\text{ and }M_-,\\
0&\text{otherwise}.
\end{cases}
\]
The linear part of the gluing map is given by the matrix
\[
A(k)=\begin{pmatrix}-1&-k\\0&1\end{pmatrix}.
\]
Note that all twelve gluing maps commute with $\tau$.
Thus $\tau$ induces an involution on $Y_0$.

\subsection{The identification of $Y$ with the model}\label{sec:identification-y}

We choose the tubular neighborhoods and the local coordinates in
Section~\ref{sec:symmetric} to be compatible with complex conjugation.

\begin{proposition}\label{prop:identification-y}
Let $\pi:Y_0\to S^1$ denote the projection onto the second factor
on each piece. There is a diffeomorphism $\Phi:Y\to Y_0$ such that
\[
\Phi(\overline{x})=\tau\Phi(x),\qquad \pi\circ\Phi=\frac{f}{|f|}.
\]
\end{proposition}

\begin{proof}
For each of the eight pieces we will construct a diffeomorphism
\[
\Phi_C:B(C)\longrightarrow P\times S^1
\]
of the form
\[
\Phi_C(x)=\left(p_C(x),\frac{f(x)}{|f(x)|}\right).
\]
It remains to specify the maps $p_C$ and check that the resulting
identifications agree on the twelve tori.

On the eight spheres we use the following projective coordinates.
\[
\begin{array}{c|c@{\qquad}c|c}
C&w&C&w\\ \hline
E_+&\dfrac{Y}{Y-X}&E_-&\dfrac{Y-X-Z}{Y-Z}\\[3mm]
F_+&\dfrac{Y-Z}{Y}&F_-&\dfrac{Y-X}{Y-X-Z}\\[3mm]
L_+&-Z/X&L_-&X/Z\\[2mm]
M_+&X/Z&M_-&-Z/X
\end{array}
\]
The three intersection points correspond to $0,1,\infty$, in the
order given in the previous table.

Let $a$ denote the degree of $f/|f|$ on a positively oriented normal
circle to $C$. We identify the corresponding pair of pants with $P$,
matching the real arcs and preserving orientation
if $a=1$, reversing orientation if $a=-1$. We choose the identification
on one of the two hexagons and extend it to the other by complex
conjugation and reflection across the equator.

At the three intersection points we choose local coordinates on $C$
with the same positive real directions as
\[
w,\qquad w-1,\qquad -1/w,
\]
respectively. If $z$ denotes such a coordinate, we take
\[
\theta=a\arg z.
\]

For the four exceptional spheres we use a slightly larger disk of radius
$r'$ at $1$, where $r<r'<\pi/3$, leaving room for the half-annuli
corresponding to $V_0$ and $I$.

Composing the normal bundle projections with these identifications
gives the maps $p_C$ on the eight original faces.

Let $a,b$ be the degrees of $f/|f|$ on positively oriented normal
circles to $C,D$, respectively. Near an intersection of $C$ and $D$
we have local coordinates in which
\[
C=\{z_1=0\},\qquad D=\{z_2=0\},\qquad
f=\sigma z_1^az_2^b,
\]
where $\sigma=\pm1$. Here we have absorbed a nowhere vanishing
holomorphic function with positive real value at the intersection
point into one of the coordinates.

The two angular coordinates on the common torus are
\[
\theta=a\arg z_2,\qquad \theta'=b\arg z_1.
\]
Since $\varphi=\arg f$, we get
\[
\theta+\theta'=ab\varphi+\delta,
\]
where $\delta=0$ if $\sigma=1$ and $\delta=\pi$ if $\sigma=-1$.

Using the projective coordinates above, a direct substitution into $f$
gives $\sigma=ab$ at the four intersections of $E_\pm$ with $L_\pm,M_\pm$
and $\sigma=-ab$ at the four intersections of $F_\pm$ with $L_\pm,M_\pm$.
At $L_+\cap M_-$ and $L_-\cap M_+$ we get $-1$ and $1$,
respectively.

Since $k=-ab$, these are precisely the ten gluing maps in the
definition of $Y_0$.

It remains to consider $V_0$ and $I$. We use the projective coordinates
\[
q=\frac{Z-Y}{Y}\quad\text{on }V_0,\qquad
q=\frac{Y-X}{Y}\quad\text{on }I.
\]
In both cases the intersections with the exceptional spheres labeled
$+$ and $-$ correspond to $\infty$ and $0$, respectively.

Taking $1/q$ and $q$ as local coordinates at these points, the remaining
part of each sphere is the annulus
\[
R^{-1}\leq |q|\leq R,\qquad R=\epsilon^{-1}.
\]
We divide it along $|q|=1$.

Write $\psi=\arg q$. The same calculation as above gives the following
angular coordinates at the two ends of the annuli.
\[
\begin{array}{c|cc}
 &\theta_+&\theta_-\\ \hline
V_0&\varphi+\psi&\varphi-\psi\\
I&\varphi-\psi&\varphi+\psi
\end{array}
\]

We extend the parametrizations over the two halves by keeping both
angular coordinates fixed and varying the geodesic distance from the
center of disk $1$ according to
\[
r+(r'-r)\frac{\bigl|\log |q|\bigr|}{\log R}.
\]

On the middle torus we have in both cases
\[
\theta_++\theta_-=2\varphi.
\]
This gives the required gluing matrix $A(-2)$.

In this description we have removed the four corners corresponding
to the intersections of $V_0$ and $I$ with the exceptional spheres
and introduced two new corners corresponding to the middle tori
of the two annuli.

With compatible product collars the eight maps $\Phi_C$ give the
required diffeomorphism.
\end{proof}

\section{The gluing}\label{sec:gluing}

In the usual symplectic sum \cite{Gompf} there are two choices involved in the
gluing. First we choose an area preserving diffeomorphism between the
two surfaces. We then lift this diffeomorphism to an identification of
the normal circle bundles reversing the orientation of the fibers.
The second choice is a relative framing.

We first discuss the case of eight pairwise identifications. In the
two examples below we make seven such identifications and introduce
an additional Dehn twist in the last one.

\subsection{The standard gluing}

Take two copies $K_1,K_2$ of $K$. We denote the eight pieces of
$Y_i=\partial K_i$ by
\[
E_{i,\pm},\quad F_{i,\pm},\quad L_{i,\pm},\quad M_{i,\pm}.
\]
Divide the sixteen pieces into eight pairs, possibly pairing two
pieces belonging to the same copy of $K$.

For each pair we choose an orientation reversing diffeomorphism between
the two pieces.

\subsection{Gluing two pieces}\label{sec:two-pieces}

In order to use the same winding numbers as in \cite{SzaboOdd}, it will
be convenient to make a change of coordinates. Let $a$ denote the degree
of $f/|f|$ on a positively oriented normal circle to $C$. From now on
we use the complex orientation on each of the eight bases. Thus for
$a=-1$ we compose the identification of Section~\ref{sec:topological}
with the reflection $\rho$.

In terms of the angles of Section~\ref{sec:topological} we put
\[
\psi=a\theta,\qquad \alpha=a\varphi+m_i\psi,
\]
where the integers $m_i$ are given by the following table.
\[
\begin{array}{c|rrr}
 &0&1&\infty\\ \hline
E_\pm,F_\pm&-1&0&1\\
L_\pm,M_\pm&1&-1&0
\end{array}
\]
Since the three integers in each row add up to zero, the change in the
normal coordinate extends over the pair of pants. We fix such an
extension.

These coordinates give the bases of \cite[(2.4)]{SzaboOdd}. Our circles
$0,1,\infty$ correspond to circles $0,2,1$, respectively, in that paper.

To identify two pieces we first choose a diffeomorphism
\[
h:P\longrightarrow P.
\]
Let $s=\deg h$. We then choose a smooth map
\[
\gamma:P\longrightarrow\mathbb R/2\pi\mathbb Z.
\]
The gluing map is given by
\[
(p,\alpha)\longmapsto
\bigl(h(p),-s\alpha+\gamma(p)\bigr).
\]

On the three boundary tori we take the maps to be affine, given by
\[
\begin{pmatrix}\alpha'\\\psi'\end{pmatrix}
=
\begin{pmatrix}-s&j_i\\0&s\end{pmatrix}
\begin{pmatrix}\alpha\\\psi\end{pmatrix}
+
\begin{pmatrix}c_i\\b_i\end{pmatrix}.
\]
Here $j_i$ denotes the winding number of $\gamma$ along circle $i$.
The condition for extending $\gamma$ over the pair of pants is
\[
j_0+j_1+j_\infty=0.
\]

Once the boundary maps are fixed, it suffices to specify the images
under $h$ of two of the real arcs, up to isotopy relative to their
endpoints, and the change in a lift of $\gamma$ along each of these
arcs. Indeed, cutting along two real arcs gives a disk.

\subsection{The corner condition}\label{sec:corner-condition}

Let us first compute the changes of coordinates between neighboring
pieces of $Y$ in the coordinates of Section~\ref{sec:two-pieces}. Put
\[
S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
W=\begin{pmatrix}1&1\\1&0\end{pmatrix},\qquad
D=\begin{pmatrix}1&0\\2&-1\end{pmatrix}.
\]
Write $q=(\alpha,\psi)^t$. Using the formulas of
Section~\ref{sec:topological} we get the following table. The maps
are given by
\[
q'=Aq+\pi v.
\]
\[
\begin{array}{cc|c|c}
\text{From}&\text{To}&A&v\\ \hline
E_+&L_+&W&(0,0)\\
E_-&M_-&W&(0,0)\\
F_+&L_-&W&(0,1)\\
F_-&M_+&W&(0,1)\\ \hline
E_+&M_+&S&(1,1)\\
E_-&L_-&S&(1,1)\\
F_+&L_+&S&(0,0)\\
F_-&M_-&S&(0,0)\\
L_+&M_-&S&(1,1)\\
L_-&M_+&S&(0,0)\\ \hline
E_+&E_-&D&(0,0)\\
F_+&F_-&D&(0,0)
\end{array}
\]

We can now describe the corner condition. Start on one of the boundary
tori of a piece. Apply the gluing map and then change coordinates to
the neighboring piece using the above table. Continue until we return
to the original torus and piece.

We require that the composition of these affine maps be the identity.
In particular, the product of the corresponding matrices has to be
the identity and the translation has to vanish modulo $2\pi$.
For similar conditions on the winding numbers and the gluing
matrices, see \cite[Proposition~4.3]{GM}.

Choose product collars along the boundary tori and take the gluing
maps on these collars to be products of the boundary maps with the
identity.

\begin{proposition}\label{prop:corner-condition}
Suppose that the gluing maps are orientation reversing and that the
composition of the affine maps around each corner cycle is the
identity. Then the resulting space admits the structure of a closed
oriented smooth four-manifold.
\end{proposition}

\begin{proof}
Away from the corner tori the assertion follows from the usual
gluing along the boundary. For a cycle of length $l$ we have $l$
quadrants meeting along a torus. Transport the angular coordinates
of the first torus around the cycle. By assumption these coordinates
agree when we return to the first torus. Identifying the quadrants
with consecutive sectors of angle $2\pi/l$ gives a neighborhood
$T^2\times D^2$.
\end{proof}

We call the resulting four-manifold a \emph{cornered-folded sum} of
$K_1$ and $K_2$. We will use the same terminology for the variation
described in the next subsection.

\subsection{A variation of the standard gluing}\label{sec:variation}

Consider a piece $B_0=P\times S^1$ and two of its neighboring pieces
$B_1,B_2$. Suppose we glue $B_1$ to $B_2$ in such a way that the two
boundary tori they share with $B_0$ are identified with each other.

Suppose furthermore that the induced identification reverses the
orientation of the two boundary circles of $P$ and preserves the
orientation of the circle fibers. Identifying these two boundary
circles gives a torus with a disk removed. Denote this surface by
$\Sigma$. The resulting circle bundle over $\Sigma$ is trivial.

We can use this observation to modify the standard gluing. We first
make seven of the eight identifications. In our examples the two
remaining pieces become copies of
\[
\Sigma\times S^1.
\]
We can now use a diffeomorphism of $\Sigma$ which does not preserve
the original decomposition into a pair of pants. In particular, we
can introduce a Dehn twist along a curve intersecting the identified
circle once.

In both examples we identify circles $0$ and $\infty$. Let $B$ be a
parallel copy of circle $0$ and let $T$ be the closed curve obtained
from an arc joining the two circles, as in Figure~\ref{fig:punctured-torus}.
Orient the curves so that $T\cdot B=1$.

\begin{figure}[H]
\centering
\definecolor{ink}{RGB}{22,72,83}
\definecolor{soft}{RGB}{230,242,240}
\definecolor{teal}{RGB}{0,102,118}
\definecolor{rust}{RGB}{170,60,22}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick,font=\small]
\begin{scope}
\draw[ink,fill=soft] (0,0) ellipse (2.05 and 1.03);
\foreach \x in {-1,1}{\draw[ink,fill=white] (\x,0) circle (.46);}
\draw[->,teal] (-.54,0) -- (.54,0) node[midway,above] {$T$};
\draw[rust] (-1,0) circle (.58);
\draw[->,rust] (-.42,0) arc[start angle=0,end angle=105,radius=.58];
\node[rust] at (-1.57,.5) {$B$};
\node at (-1,0) {$0$};\node at (1,0) {$\infty$};
\node at (0,-.79) {$1$};
\end{scope}
\draw[->,ink] (2.3,0)--node[above] {glue} (3.62,0);
\begin{scope}[xshift=5.65cm]
\fill[soft] (-1.55,-1.03) rectangle (1.55,1.03);
\draw[teal] (-1.55,-1.03) rectangle (1.55,1.03);
\foreach \y in {-1.03,1.03}{\draw[->,teal] (-.2,\y)--(.2,\y);}
\foreach \x in {-1.55,1.55}{\draw[->,teal] (\x,-.2)--(\x,.2);}
\draw[ink,fill=white] (.7,.37) circle (.36);\node at (.7,.37) {$1$};
\draw[dashed,ink] (-.95,-1.03)--(-.95,1.03);
\draw[->,rust] (-.6,-1.03)--(-.6,.62);
\draw[rust] (-.6,.62)--(-.6,1.03);
\node[rust,right] at (-.59,.53) {$B$};
\draw[->,teal] (-1.55,-.46)--(.43,-.46);
\draw[teal] (.43,-.46)--(1.55,-.46);
\node[above,teal] at (.12,-.46) {$T$};
\node[below,ink] at (-.95,-1.04) {identified circle};
\end{scope}
\end{tikzpicture}
\caption{Identifying circles $0$ and $\infty$ gives a punctured torus.
The arc $T$ becomes a closed curve.}
\label{fig:punctured-torus}
\end{figure}

\subsection{Claude's gluing}\label{sec:claude}

We now describe Claude's construction. Within each copy of $K$ we
identify $F_{i,-}$ with $E_{i,+}$. The other identifications are
between the two copies.

Put $\bar i=3-i$. The following table describes the first seven
identifications. In the first two rows we take $i=1,2$. The second
column gives the images of circles $0,1,\infty$, in this order.

\begin{center}
\small
\setlength{\arraycolsep}{4pt}
$\begin{array}{c|c|r|c|c|c}
\text{Pieces}&\text{Circles}&s&j&c/\pi&b/\pi\\ \hline
F_{i,-}\to E_{i,+}
&\infty,0,1&1&(0,0,0)&(1,0,1)&(0,0,0)\\
L_{i,-}\to L_{\bar i,+}
&0,1,\infty&-1&(0,0,0)&(0,0,0)&(0,0,0)\\
E_{1,-}\to E_{2,-}
&1,0,\infty&-1&(0,0,0)&(1,1,1)&(1,1,1)\\
F_{1,+}\to F_{2,+}
&1,0,\infty&-1&(0,0,0)&(1,1,1)&(1,1,1)\\
M_{1,-}\to M_{2,-}
&\infty,1,0&-1&(1,-2,1)&(1,1,1)&(0,1,0)
\end{array}$
\end{center}

For the extensions over the pairs of pants we use the parametrizations
and maps of (5.4) and (5.5) in \cite{Kronheimer}.

\subsubsection*{The last identification}

Consider $M_{i,+}$. Its boundary circles $0$ and $\infty$ correspond
to $E_{i,+}$ and $F_{i,-}$, respectively. Thus the first identification
in the table identifies these two boundary tori. Using the two tables
above, the induced map from circle $\infty$ to circle $0$ is
\[
(\alpha,\psi)\longmapsto
(\alpha-\psi,\pi-\psi).
\]

We obtain a circle bundle over a punctured torus in each copy of $K$.

Write the punctured torus as $\RR^2/\ZZ^2$ with a small disk removed
around the origin. Choose coordinates $(t,x)$ so that the identified
circle is $t=1/2$ and $T$ is given by $x=1/2$. Along the identified
circle we take
\[
2\pi x=\psi_0=\pi-\psi_\infty.
\]
Using the trivialization
of (5.7) in \cite{Kronheimer}, denote the circle coordinate by $\chi$.

Let $\beta:\mathbb R\to\mathbb R$ be a smooth nondecreasing function
which is zero near $0$ and satisfies
\[
\beta(x+1)=\beta(x)+1.
\]
For $n\in\mathbb Z$ define
\[
G_n(t,x,\chi)=(-t-n\beta(x),x,\chi).
\]
Claude's construction uses $G_1$. On the first homology of the
punctured torus the induced map is
\[
T\longmapsto -T',\qquad B\longmapsto B'-T'.
\]

Near the puncture put $\eta=\arg(t+ix)$. Since $\beta$ vanishes
there, $\eta'=\pi-\eta$. On circle $1$ of $M_+$ we take $\psi=\eta$
on both copies. Since $\chi=\alpha+\psi$, the gluing map on the
remaining boundary torus is
\[
(\alpha,\psi)\longmapsto
(\alpha+2\psi+\pi,\pi-\psi).
\]

\subsubsection*{Checking the corner condition}

Let us check some of the identities. Start on $F_{1,-}$ at its
intersection with $F_{1,+}$. The successive identifications are
\[
F_{1,-}\to E_{1,+},\qquad
L_{1,+}\to L_{2,-},\qquad
F_{2,+}\to F_{1,+}.
\]
The corresponding matrices, including the changes of coordinates
to the neighboring pieces, satisfy
\[
\begin{pmatrix}1&0\\2&1\end{pmatrix}
\begin{pmatrix}0&-1\\1&1\end{pmatrix}
\begin{pmatrix}-1&1\\-1&0\end{pmatrix}
=I.
\]
The three translation vectors, in order, are
\[
0,\quad\binom{\pi}{\pi},\quad\binom{\pi}{\pi}.
\]
The total translation is $(2\pi,4\pi)^t$, as required.

For a four-corner cycle start on $L_{1,-}$ at its intersection with
$E_{1,-}$. The successive identifications are
\[
\begin{aligned}
L_{1,-}&\to L_{2,+},&
F_{2,+}&\to F_{1,+},\\
L_{1,+}&\to L_{2,-},&
E_{2,-}&\to E_{1,-}.
\end{aligned}
\]
In this case all four matrices are equal to
\[
R=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
The translation vectors are
\[
0,\quad\binom{\pi}{\pi},\quad
\binom{\pi}{\pi},\quad0.
\]
We have $R^4=I$ and the total translation is $(-2\pi,0)^t$.

Altogether we have four three-corner cycles and two four-corner
cycles. The remaining identities are checked in the same way.
These six cycles account for twenty of the twenty-four corners.
The remaining four were used in constructing the two punctured tori.

\subsection{An alternative gluing}\label{sec:alternative}

In \cite{SzaboOdd} we use the same two copies of $K$ with different
identifications. To simplify the formulas we change the angular origins
on the target tori in the table of Section~\ref{sec:corner-condition}
by subtracting $\pi v$. Thus all twelve changes of coordinates are linear.

The following table gives the first seven identifications. We use the
numbering of the rows in \cite{SzaboOdd}, with the boundary circles
listed in our order $0,1,\infty$.
\[
\begin{array}{c|c|c|r|c}
 &\text{Pieces}&\text{Circles}&s&j\\ \hline
1&F_{1,-}\to L_{2,+}&\infty,1,0&-1&(0,-2,2)\\
2&E_{1,-}\to M_{2,-}&0,1,\infty&-1&(0,-1,1)\\
3&F_{1,+}\to M_{2,+}&0,1,\infty&-1&(0,0,0)\\
4&L_{1,-}\to F_{2,-}&1,0,\infty&-1&(0,1,-1)\\
5&L_{1,+}\to M_{1,+}&1,\infty,0&1&(-1,0,1)\\
6&M_{1,-}\to E_{2,+}&1,0,\infty&-1&(0,1,-1)\\
7&E_{2,-}\to F_{2,+}&1,\infty,0&1&(0,0,0)
\end{array}
\]
We take all translations to be zero. For each row we also choose the
images of two real arcs and the changes in a lift of $\gamma$ along
these arcs, as in Section~\ref{sec:two-pieces}.

\subsubsection*{The last identification}

The two remaining pieces are $E_{1,+}$ and $L_{2,-}$. Row 5 identifies
circles $0$ and $\infty$ of $E_{1,+}$, and row 7 identifies the
corresponding circles of $L_{2,-}$. The induced maps from circle $0$
to circle $\infty$ are
\[
\begin{array}{c|c}
E_{1,+}&(\alpha,\psi)\mapsto(\alpha,-\psi)\\
L_{2,-}&(\alpha,\psi)\mapsto(\alpha-\psi,-\psi).
\end{array}
\]

Thus we obtain two circle bundles over punctured tori. On the first
we take $\chi=\alpha$. On the second we change the normal coordinate
according to
\[
\begin{array}{c|ccc}
 &0&1&\infty\\ \hline
\chi&\alpha-\psi&\alpha+\psi&\alpha
\end{array}
\]
and fix an extension over the pair of pants. The new circle coordinates
agree under the identifications.

We again take $t=1/2$ for the identified circle and $x=1/2$ for $T$.
This time along the identified circle we have
\[
2\pi x=\psi_0=-\psi_\infty.
\]
We use the map $G_1$ of Section~\ref{sec:claude} and take
$\psi=\eta$ on the source and $\psi'=\eta'-\pi$ on the target.
Thus $\psi'=-\psi$. Since $\chi=\alpha$ and
$\chi'=\alpha'+\psi'$ on the remaining boundary torus, the map is
\[
(\alpha,\psi)\longmapsto(\alpha+\psi,-\psi).
\]
Thus the last winding number is $1$, as in \cite{SzaboOdd}.

\subsubsection*{Checking the corner condition}

Start on $F_{1,-}$ at its intersection with $M_{1,+}$. The successive
identifications are
\[
F_{1,-}\to L_{2,+},\qquad
E_{2,+}\to M_{1,-},\qquad
L_{1,+}\to M_{1,+}.
\]
The corresponding product is
\[
\begin{pmatrix}0&1\\-1&-1\end{pmatrix}
\begin{pmatrix}0&-1\\1&1\end{pmatrix}
\begin{pmatrix}0&-1\\1&1\end{pmatrix}
=I.
\]

For a four-corner cycle start on $E_{1,-}$ at its intersection with
$M_{1,-}$. The successive identifications are
\[
\begin{aligned}
E_{1,-}&\to M_{2,-},&
F_{2,-}&\to L_{1,-},\\
F_{1,+}&\to M_{2,+},&
E_{2,+}&\to M_{1,-}.
\end{aligned}
\]
All four matrices are equal to
\[
R=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
The corner condition follows from $R^4=I$.

As in Claude's construction, there are four three-corner cycles and
two four-corner cycles.

\section{The winding numbers}\label{sec:flexibility}

Fix the pairing of the pieces, the identifications of the boundary
circles and the degrees of the maps between the pairs of pants.

\subsection{Uniqueness of the winding numbers}\label{sec:winding-uniqueness}

\begin{lemma}\label{lem:triangle-windings}
For a three-corner cycle there is at most one choice of the three
winding numbers satisfying the corner condition.
\end{lemma}

\begin{proof}
Write
\[
H_i=Q_i
\begin{pmatrix}-s_i&j_i\\0&s_i\end{pmatrix},
\]
where $Q_i$ is the matrix of the change of coordinates to the
neighboring piece.

Consider a three-corner cycle. We have
\[
H_2H_1=H_3^{-1}.
\]
The lower left entry of $H_3^{-1}$ is independent of $j_3$. The
lower left entry of $H_2H_1$ is linear in $j_2$ with coefficient
$-s_1(Q_1)_{21}(Q_2)_{21}\ne 0$. Thus $j_2$ is determined. Starting
at the other two corners determines $j_1$ and $j_3$.
\end{proof}

\begin{proposition}\label{prop:unique-windings}
In both constructions of Sections~\ref{sec:claude} and
\ref{sec:alternative} the pairing of the pieces, the identification
of the boundary circles, the degrees and the corner conditions
uniquely determine the boundary winding numbers.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:triangle-windings} the four three-corner cycles
in each example determine two winding numbers in each of five rows
and one winding number in each of the remaining two rows. The
condition that the three winding numbers in each row add up to zero
leaves two unknowns, in addition to the last winding number $r$.

In Claude's construction the two rows corresponding to $L_{1,-}$ and
$L_{2,-}$ have winding numbers
\[
(a,-a,0),\qquad(b,-b,0).
\]
Let $r$ denote the last winding number on $M_+$.

For the four-corner cycle starting on $L_{1,-}$ at its intersection
with $M_{1,+}$, the equation
\[
H_2H_1=(H_4H_3)^{-1}
\]
gives
\[
\begin{pmatrix}-1&a\\-2&2a-1\end{pmatrix}
=
\begin{pmatrix}-br-1&-b\\-r&-1\end{pmatrix}.
\]
Hence $a=b=0$ and $r=2$.

For the alternative gluing, rows 2 and 3 have winding numbers
\[
(a,-1-a,1),\qquad(b,-b,0).
\]
Let $r$ denote the last winding number.

Start on $E_{1,+}$ at its intersection with $E_{1,-}$. Comparing
the first columns of the same matrix identity gives
\[
\binom{-b}{1-2b}=\binom{4a}{2a+1}.
\]
Thus $a=b=0$. The return matrix is now
\[
\begin{pmatrix}1&r-1\\0&1\end{pmatrix},
\]
so $r=1$.
\end{proof}

\subsection{Infinitely many choices of winding numbers}\label{sec:infinitely-many}

In the table of Section~\ref{sec:alternative} interchange $F_{1,-}$
and $F_{2,-}$. Keep the other five rows and the identification of the
punctured tori unchanged.

Let $a,b,c$ be arbitrary integers satisfying $a+b+c=0$. Replace rows
1 and 4 by
\[
\begin{array}{c|c|c|r|c}
 &\text{Pieces}&\text{Circles}&s&j\\ \hline
1&F_{2,-}\to L_{2,+}&\infty,1,0&1&(-b-1,2-a,-c-1)\\
4&L_{1,-}\to F_{1,-}&1,0,\infty&1&(a,b,c)
\end{array}
\]

There are now three corner cycles, of lengths $6,7,7$. To see how
the winding numbers arise, write $(x,y,z)$ for the winding numbers
in the first row. Put
\[
U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix}.
\]
Starting on $F_{2,-}$ at circles $0,1,\infty$, respectively, we get
the return matrices
\[
U(-x-b-1),\qquad U(2-y-a),\qquad U(-z-c-1).
\]
Thus the corner conditions are
\[
x+b+1=0,\qquad y+a-2=0,\qquad z+c+1=0.
\]
Since $x+y+z=0$, we can choose $a,b$ independently.

\subsection{A standard gluing with four parameters}\label{sec:four-parameters}

\begin{proposition}\label{prop:four-parameters}
There is a standard gluing with fixed pairings, circle identifications
and degrees for which four boundary winding numbers can be prescribed
independently.
\end{proposition}

\begin{proof}
In this example all eight identifications are between pieces belonging
to different copies of $K$.

Start again with the table of Section~\ref{sec:alternative}. Keep
rows $1,2,3,4,6$. The remaining three identifications are given by
\[
\begin{array}{c|c|c|r|c}
 &\text{Pieces}&\text{Circles}&s&j\\ \hline
0&E_{1,+}\to L_{2,-}&0,1,\infty&-1&(0,1,-1)\\
5&L_{1,+}\to E_{2,-}&0,\infty,1&-1&(a,b,-a-b)\\
7&M_{1,+}\to F_{2,+}&1,\infty,0&-1&(c,d,-c-d)
\end{array}
\]
where $a,b,c,d$ are arbitrary integers.

There are three corner cycles of lengths $4,4,16$. The two
four-corner cycles are unchanged from Section~\ref{sec:alternative}.

For the sixteen-corner cycle start on $E_{1,+}$ at its intersection
with $L_{1,+}$. Writing $\bar i$ for the inverse of the identification
in row $i$, the successive rows are
\[
(0,\bar5),\quad
(6,\bar1,7,\bar0,7,\bar4,2,\bar5),\quad
(3,\bar4,7),\quad
(\bar1,6,\bar5).
\]
Put
\[
T(n)=\begin{pmatrix}1&0\\n&1\end{pmatrix}.
\]
The products of the matrices in these four groups, in order, are
\[
-T(-b),\qquad -T(d-a),\qquad
-T(1-d),\qquad -T(a+b-1).
\]
Since the four arguments add up to zero, the product is the identity.
\end{proof}

\section{The symplectic construction}\label{sec:symplectic}

We will show that the two constructions of Sections~\ref{sec:claude}
and~\ref{sec:alternative} give symplectic four-manifolds. We use
several ideas from \cite{Kronheimer} and \cite{SzaboOdd}.

\subsection{The areas}

Consider the configuration of ten spheres in
$X=\CP^2\#5\overline{\CP}{}^2$ described in Section~\ref{sec:symmetric}.

\begin{lemma}\label{lem:sphere-areas}
For $0<\epsilon<1/2$ there is a symplectic form on $X$ for which
the ten spheres are symplectic, intersect orthogonally and have
the following areas.
\[
\begin{array}{c|c}
\text{Spheres}&\text{Area}\\ \hline
L_\pm,M_\pm&1\\
E_\pm,F_\pm&1-\epsilon\\
V_0,I&2\epsilon
\end{array}
\]
\end{lemma}

\begin{proof}
Let $H$ denote the line class and put $E=E_++E_-+F_++F_-$.
Consider the pencil of lines through $o$ and the pencil of conics
through $p_0,p_1,p_2,p_3$. Together with the blowdown map these give
a map
\[
X\longrightarrow\CP^1\times\CP^1\times\CP^2.
\]
On the three factors take Fubini--Study forms giving a line area
$1-2\epsilon$, $1-\epsilon$ and $2\epsilon$, respectively.

The pullback of the product form is symplectic. Indeed, the first
pencil restricts to a diffeomorphism on $E_o$ and the second restricts
to a diffeomorphism on each of the other four exceptional spheres.
Thus the map is a complex immersion. The ten spheres are symplectic and
\[
\begin{aligned}
{[\omega]}&=(1-2\epsilon)(H-E_o)+(1-\epsilon)(2H-E)+2\epsilon H\\
&=(3-2\epsilon)H-(1-\epsilon)E-(1-2\epsilon)E_o.
\end{aligned}
\]
This gives the desired areas. By \cite[Lemma~2.3]{Gompf} we can
isotope the spheres near their intersection points to make them
orthogonal. Pulling back the symplectic form by the ambient isotopy
gives the desired form.
\end{proof}

\subsection{The two constructions}\label{sec:two-constructions}\label{sec:symplectic-corners}

\begin{theorem}\label{thm:symplectic-gluing}
The four-manifolds constructed in Sections~\ref{sec:claude}
and~\ref{sec:alternative} admit symplectic structures for which the
corner tori are Lagrangian. The same holds if we replace $G_1$ by
$G_n$ for any integer $n$.
\end{theorem}

\begin{proof}
We first take $n=0$. The reflection $G_0(t,x,\chi)=(-t,x,\chi)$
fixes the circle $t=1/2$. Cutting along this circle gives a standard
gluing with the following eighth rows in Sections~\ref{sec:claude}
and~\ref{sec:alternative}, respectively.
\[
\begin{array}{c|c|r|c|c|c}
\text{Pieces}&\text{Circles}&s&j&c/\pi&b/\pi\\ \hline
M_{1,+}\to M_{2,+}&\infty,1,0&-1&(-1,2,-1)&(1,1,0)&(1,1,1)\\
E_{1,+}\to L_{2,-}&\infty,1,0&-1&(0,1,-1)&(0,0,0)&(0,0,0)
\end{array}
\]
In each case the four corners used to form the punctured tori
give one additional four-corner cycle.

Starting with the form of Lemma~\ref{lem:sphere-areas}, collapse
$V_0$ and $I$ as in \cite{Kronheimer}. By the symplectic neighborhood
theorem the local model for either sphere is obtained from
$\CC^2/\{\pm1\}$ by deleting the ball $\pi|z|^2<2\epsilon$ and
collapsing the Hopf circles on its boundary. The two spheres meeting
it correspond to the coordinate axes. Reversing this operation adds
a disk of area $\epsilon$ to each of $E_\pm,F_\pm$. Thus all eight
spheres have area one.

Keep the normal angle at $\rho=r^2/2=0$ to obtain the faces of $K$.
Near a face the form is $\omega=\pi^*\sigma+d(\rho\eta)$, where
$\sigma$ is the area form on the base and $\eta$ is a connection on
the normal circle bundle. Use $\omega$ on $K_1$ and $-\omega$ on
$K_2$.

Near each boundary circle choose area coordinates $(u,\psi)$ so that
$\sigma=du\wedge d\psi$. On these collars the base maps are given by
\[
(u,\psi)\longmapsto(u,s\psi+b).
\]
Since the areas agree, Moser's argument \cite{Moser} gives
$h^*\sigma'=s\sigma$ after an isotopy relative to the collars.
In both constructions $s=1$ for identifications within a copy and
$s=-1$ otherwise.

We first glue at the corners. In angular coordinates
$q=(\alpha,\psi)^t$ and dual coordinates $p$ the form is
$\pm\sum_i dp_i\wedge dq_i$. At an orbifold point take
$\alpha=\theta_1+\theta_2$, $\psi=2\theta_2$, where
$\theta_i=\arg z_i$. On the exceptional sphere in the resolution,
the coordinate of Section~\ref{sec:topological} is $z_2/z_1$.
Thus $\psi=\alpha+\arg(z_2/z_1)$, in agreement with the
parametrization there. Interchanging the axes gives the matrix $D$
of Section~\ref{sec:corner-condition}.

The face map $q'=Aq+c$ extends symplectically by
\[
p'=sA^{-t}p,\qquad
A=\begin{pmatrix}-s&j\\0&s\end{pmatrix}.
\]
Since $p'_1=-p_1$, consecutive sectors lie on opposite sides of
their common edge. Each sector is a linear image of a quadrant,
so its angle is strictly less than $\pi$. By the corner condition
we return to the original coordinates. Thus the sum of the angles
is a positive multiple of $2\pi$. With only three or four sectors
it must be $2\pi$. This gives a disk transverse to each corner
torus, and the torus $p=0$ is Lagrangian.

The face identifications now extend over collars by the relative
Moser argument, keeping the corner charts fixed. Indeed, in a common
collar the two forms induce the same orientation and agree on the
face, so their convex combinations are symplectic near the face.

At the additional corner torus the two parts of the last face have the
same circle direction. In the normal disk they therefore correspond to
opposite rays. On $\Sigma\times S^1$ the form pulls back from $\Sigma$,
so $\Lambda=T\times S^1$ is Lagrangian, see
Figure~\ref{fig:punctured-torus}.

Take area coordinates $(t,x)$ near $T=\{x=1/2\}$. With a suitable
coordinate $y$ normal to the face the form near $\Lambda$ is
\[
dt\wedge dx+dy\wedge d\chi.
\]
Choose $\beta'$ supported near $1/2$ modulo one. Since
\[
G_0^{-1}G_n(t,x,\chi)=(t+n\beta(x),x,\chi),
\]
replacing $G_0$ by $G_n$ is Luttinger surgery on $\Lambda$ in the
$T$-direction with $n$ twists \cite{Luttinger,ADK}. The other six
corner tori are disjoint from the surgery.
\end{proof}

\subsection{The examples of Section~\ref{sec:flexibility}}

For longer cycles we have to check that the sectors go around the
origin exactly once. In the notation of Section~\ref{sec:winding-uniqueness} put
\[
L_1=I,\quad \varepsilon_1=1,\quad
L_{i+1}=H_iL_i,\quad \varepsilon_{i+1}=s_i\varepsilon_i.
\]
In the coordinates of the first sector the successive normals are
$n_i=\varepsilon_i L_i^{-1}\binom10$, see \cite[(4.8)]{SzaboOdd}.
Indeed, the $i$-th sector is given by
$p\cdot n_i\leq0$ and $p\cdot n_{i+1}\geq0$, and
\[
\det(n_i,n_{i+1})=-s_i(H_i)_{21}=(Q_i)_{21}>0.
\]
In the six-corner cycle of Section~\ref{sec:infinitely-many}, starting
at circle $0$ of $F_{2,-}$, we get
\[
n_1=(1,0),\quad n_2=(-b-2,1),\quad
n_3=(b+1,-1),\quad n_4=(1,0).
\]
In the sixteen-corner cycle of Section~\ref{sec:four-parameters},
starting as in that section, we get
\[
n_2=n_5=(0,1).
\]
In both cases the normals make a full turn before completing the cycle.
Thus neither family satisfies the symplectic corner condition.

\section{Topology of the resulting four-manifolds}\label{sec:topology}

\subsection{The fundamental group}\label{sec:fundamental-group}

We assume that the resulting manifold is connected.
We use van Kampen's theorem to get a presentation of the fundamental
group from the gluing description.

First delete the interiors of the neighborhoods $T^2\times D^2$ of the
corner tori. Denote the resulting four-manifold by $X^0$.

Start with the fundamental groups of the two copies of $K$. Choose
basepoints in the two copies and a path connecting them through one of
the identifications. Each of the remaining seven identifications gives
an additional generator.

For an identification $g:B\to B'$ with corresponding generator $t$,
the relations are
\[
t\,i_*(a)\,t^{-1}=i'_*(g_*(a)),\qquad a\in\pi_1(B),
\]
where $i,i'$ denote the inclusions, with appropriate choices of paths.
For the distinguished identification we take $t=1$.

In the case of Section~\ref{sec:variation} we first make the seven
identifications and then apply the same procedure to the two circle
bundles over punctured tori.

Finally, filling in each corner torus kills its meridian. Thus
\[
\pi_1(X)=\pi_1(X^0)/\langle\!\langle m_1,\ldots,m_k\rangle\!\rangle,
\]
where $m_i$ goes around the corresponding corner at fixed angular
coordinates.

For example, in the four-parameter family of
Section~\ref{sec:four-parameters} we have eight identifications and
three corner cycles. Killing the fundamental groups of both copies
of $K$ leaves seven generators and three relations. Thus $b_1(X)\geq4$.

\subsection{The two constructions}\label{sec:torus-exterior}

In Claude's construction let $C$ be the exterior of the fixed torus
$T_0$, let $m$ be its meridian and let $\ell_0$ be the Lagrangian
push-off of the lift of the base curve of Section~\ref{sec:fixed-torus}
at constant fiber angle. With the orientations of
\cite[Section~10.1]{Kronheimer}, equation~(10.1) of that paper gives
\[
\pi_1(C)=\ZZ\langle m\rangle,\qquad \ell_0=2m.
\]
Filling in the torus kills $m$, so the resulting four-manifold is
simply connected.

For the alternative gluing of Section~\ref{sec:alternative} consider
the three-corner cycle starting at $F_{1,-}\cap M_{1,+}$. Denote the
corresponding torus by $T$ and let
\[
E=X-\operatorname{int}(T^2\times D^2).
\]
Write $\mu_D$ for the normal circle to a sphere $D$. At the corner
$M_{1,-}\cap L_{1,+}$ take $-\mu_{M_{1,-}}$ and $\mu_{L_{1,+}}$
as the two angular directions on $T$, in this order. Denote the
Lagrangian push-off of the first circle by $\ell$. In the dual
$p$-coordinates let $s_0$ go counterclockwise around the normal
disk at fixed angles.

For the choice of gluing maps in \cite[Proposition~5.1]{SzaboOdd}
we have
\[
\pi_1(E)=\ZZ\langle\ell\rangle.
\]
Write $s_0=k\ell$ in $\pi_1(E)$. Filling in $T$ kills $s_0$, so
\[
\pi_1(X)=\ZZ/k\ZZ.
\]

\subsection{The Euler characteristic and the signature}

\begin{proposition}\label{prop:euler-signature}
For the two gluings of Section~\ref{sec:torus-exterior} we have
\[
e(X)=4,\qquad \sigma(X)=0.
\]
\end{proposition}

\begin{proof}
The ten spheres of Section~\ref{sec:symmetric} have fourteen
intersection points. Thus
\[
e(K)=3+5-(20-14)=2.
\]
The pieces along which we glue and the corner tori have Euler
characteristic zero. Hence $e(X)=4$.

Since $X$ is symplectic, $1-b_1(X)+b_2^+(X)$ is even.
If $b_1(X)=0$, then $b_2(X)=2$ and $b_2^+(X)=1$.

It remains to consider the alternative gluing when $k=0$. In this
case $b_1(X)=1$ and $b_2(X)=4$. The meridian $s_0$ bounds a surface
in $E$. Capping it with a normal disk gives a class intersecting $T$
once. Since $T^2=0$, the intersection form is indefinite. Thus
$b_2^+(X)$ is even and strictly between zero and four, so
$b_2^+(X)=b_2^-(X)=2$.
\end{proof}

\section{Lagrangian tori and surgeries}\label{sec:surgeries}

The symplectic construction of Section~\ref{sec:symplectic} gives a
number of Lagrangian tori. Indeed, each corner torus is Lagrangian,
since in the coordinates of Section~\ref{sec:symplectic-corners} the
symplectic form is given by
\[
dp_1\wedge dq_1+dp_2\wedge dq_2
\]
and the torus is given by $p_1=p_2=0$.

In Claude's construction there is an additional Lagrangian torus
coming from the symmetry of the construction.

\subsection{The fixed torus}\label{sec:fixed-torus}

Consider the gluing of Section~\ref{sec:claude}. Interchanging the
two copies of $K$ gives an involution $\iota$. We can choose the
symplectic form so that $\iota^*\omega=-\omega$.

In the proof of Theorem~\ref{thm:symplectic-gluing} we make the same
choices on the two copies of $K$. For a piece identified with its
copy by an orientation reversing involution $h$ on the base, we use
the area form
\[
\frac12(\sigma-h^*\sigma).
\]
This agrees with $\sigma$ on the boundary collars. The corner charts
are exchanged with opposite signs, and the relative Moser argument
can be carried out equivariantly. Near the Luttinger surgery the
involution is given by
\[
(t,x,y,\chi)\longmapsto(-t-\beta(x),x,-y,\chi),
\]
which takes $dt\wedge dx+dy\wedge d\chi$ to its negative.

In particular the fixed point set is Lagrangian. On the piece
identified by $G_1$ the fixed points are given by
\[
2t+\beta(x)=0\pmod 1.
\]
For each $x$ there are two solutions on the unpunctured torus. As $x$
goes around the circle once, the two solutions are interchanged.
Thus we get a single curve of homology class $(-1,2)$.

At the puncture the curve continues through the piece corresponding
to $M_-$. Taking the circle fibers over this closed curve gives the
fixed torus, see \cite[Sections~3 and~5]{Kronheimer}.

With the notation of Section~\ref{sec:torus-exterior} consider the
torus surgeries on $T_0$ with meridians
\[
(4n-1)m-2n\ell_0,\qquad n\geq0.
\]
Since $\ell_0=2m$ in $\pi_1(C)$, each of these represents $-m$.
Thus the resulting manifolds are simply connected.

These manifolds are all homeomorphic to $S^2\times S^2$ and are
pairwise nondiffeomorphic as oriented manifolds. For $n\geq1$ they
admit no symplectic structure in the surgery orientation, see
\cite[Theorem~1.2]{Kronheimer}.

\subsection{Surgery on a corner torus}\label{sec:corner-surgery}

We now return to the alternative gluing and the Lagrangian torus $T$
of Section~\ref{sec:torus-exterior}.

Recall that
\[
\pi_1(E)=\ZZ\langle\ell\rangle,\qquad s_0=k\ell
\]
in $\pi_1(E)$. Put
\[
\lambda=s_0-k\ell.
\]
Thus $\lambda$ is nullhomotopic in $E$.

\begin{proposition}\label{prop:corner-surgery}
For every positive integer $n$, the Luttinger surgery on $T$ with
meridian
\[
\lambda+n\ell=s_0+(n-k)\ell
\]
gives a symplectic four-manifold $X_n$ with
\[
\pi_1(X_n)=\ZZ/n\ZZ,\qquad e(X_n)=4,\qquad \sigma(X_n)=0.
\]
\end{proposition}

\begin{proof}
The new meridian represents $n\ell$ in $\pi_1(E)$, so
$\pi_1(X_n)=\ZZ/n\ZZ$. Torus surgery preserves the Euler
characteristic and the signature. Thus $e(X_n)=4$ and
$\sigma(X_n)=0$ by Proposition~\ref{prop:euler-signature}.

Since the coefficient of the meridian $s_0$ is one, this is a
Luttinger surgery \cite{Luttinger,ADK}.
\end{proof}

We can see directly from the gluing table that the intersection form
of $X_n$ is odd. Suppose that $E$ is spin. Work modulo two. On the
$i$-th boundary torus of a piece $B$ let $r_B,d_{B,i}$ be the
obstructions to lifting the product frame along the $\alpha$ and
$\psi$ circles, respectively, to a closed spin frame. At the deleted
corner use parallel tori in $E$. Since the changes of coordinates
are affine, a map $q'=Aq+c$ gives
\[
(r_B,d_{B,i})=(r_{B'},d_{B',i'})A.
\]

On a pair of pants we have
\[
d_{B,0}+d_{B,1}+d_{B,\infty}=1.
\]
Indeed, in a fixed trivialization of the tangent bundle of the pair
of pants the sum is zero. Passing to the boundary frames adds the
Euler characteristic, $-1$.

In each of rows 1 through 7 of Section~\ref{sec:alternative} the two
pieces have the same $r$. Since $D$ is the identity modulo two, the
same holds for $E_{i,+},E_{i,-}$ and for $F_{i,+},F_{i,-}$.
Thus row 7 gives
$r_{E_{2,+}}=r_{F_{2,+}}$. At circle $\infty$ of row 4, using
$W^{-1}$ and $S$ from Section~\ref{sec:corner-condition}, we get
\[
r_{F_{1,+}}+r_{L_{1,-}}=r_{M_{2,-}}+r_{F_{2,-}}.
\]
Since $r_{L_{1,-}}=r_{F_{2,-}}$, we get
$r_{M_{2,-}}=r_{F_{1,+}}=r_{L_{2,+}}$, where the last equality
follows from row 1.
But on $L_{2,+}$ the three boundary values, using $S,S,W^{-1}$,
are
\[
r_{F_{2,+}},\qquad r_{M_{2,-}},\qquad
r_{E_{2,+}}+r_{L_{2,+}}.
\]
Their sum is zero, a contradiction.

Thus $w_2(E)\ne0$. Since $H_1(E;\ZZ)=\ZZ$, the universal coefficient
theorem gives an integral class in $H_2(E;\ZZ)$ on which $w_2(E)$
evaluates nontrivially. By Wu's formula its image has odd square
in every filling of $E$, in particular in $X_n$.

For $n=1$ we obtain the simply connected exotic symplectic
$\CP^2\#\overline{\CP}^{\,2}$ constructed in \cite{SzaboOdd}.

Further torus surgeries with meridians
\[
(\lambda+\ell)+j\lambda,\qquad j\in\ZZ,
\]
give infinitely many diffeomorphism types homeomorphic to
$\CP^2\#\overline{\CP}^{\,2}$, see \cite[Theorem~1.2]{SzaboOdd}
and the product formula in \cite{MMS}.

\subsection{Changing the gluing maps}\label{sec:changing-gluings}

Changing the extension of a single gluing map can change the
fundamental group.

Consider row 6 of the table in Section~\ref{sec:alternative},
\[
M_{1,-}\longrightarrow E_{2,+}.
\]
Let $\rho$ be a smooth function of the collar coordinate on the base
of $M_{1,-}$, equal to one near circle $1$ and zero outside a small
collar of this circle. For $r\in\ZZ$ replace $\gamma$ by
\[
\gamma_r=\gamma+2\pi r\rho.
\]
This leaves all the boundary maps unchanged.

\begin{lemma}\label{lem:change-extension}
The above modification is equivalent to torus surgery on $T$ with
meridian $s_0+r\ell$.
\end{lemma}

\begin{proof}
Use the coordinates of Section~\ref{sec:torus-exterior}. The sector
at $M_{1,-}\cap L_{1,+}$ is given by $p_1\leq0$, $p_2\geq0$.
Cut the normal disk along the positive $p_2$-axis. Going
counterclockwise across this ray we use the inverse of row 6.
Since $q_1=-\alpha$ on $M_{1,-}$, the change in the gluing adds
$2\pi r\rho(|p|)$ to $q_1$.

Measure the polar angle $\vartheta$ counterclockwise from the cut.
The disk given by
\[
q_1=r(1-\rho(|p|))\vartheta,\qquad q_2=0
\]
closes up under the new identification. Near the center both angles
are constant, while on the outer boundary $q_1$ makes $r$ turns.
Thus the boundary of this disk represents $s_0+r\ell$.
\end{proof}

Taking $r=n-k$ gives all the manifolds $X_n$ of
Proposition~\ref{prop:corner-surgery} without changing any of the
boundary maps or $G_1$.

\section{Six elliptic curves}\label{sec:six-elliptic}

The two examples discussed so far have signature zero. Starting
with a configuration of six elliptic curves one can obtain a
symplectic four-manifold $X$ with
\[
b_1(X)=0,\qquad b_2^+(X)=3,\qquad b_2^-(X)=2.
\]

\subsection{The configuration}

Let
\[
\alpha=\frac{1+\sqrt{-7}}2,\qquad
\beta=1-\alpha,\qquad C=\CC/\ZZ[\alpha].
\]
In $A=C\times C$ consider the six elliptic curves $C_i$ given by the
images of the maps $z\mapsto V_i z$, where
\[
(V_0,V_1,V_2,V_3,V_4,V_5)=
\begin{pmatrix}
1&1&-\alpha&0&\beta&1\\
0&\alpha&1&1&1&-\beta
\end{pmatrix}.
\]
The intersection numbers are given by
\[
C_i\cdot C_j=|\det(V_i,V_j)|^2.
\]
Consecutive curves meet at the origin and at one other point of order
two. All other pairs meet only at the origin.

Blow up the origin. The proper transforms $D_i$ form a hexagon of
tori of self-intersection $-1$. Denote the blown-up surface by $Z$,
the exceptional sphere by $P$ and the exterior of the six tori $D_i$
by $U$.

This time we have six pieces $F_i$, each diffeomorphic to the product
of a circle with a torus with two disks removed.

Choose a K\"ahler form on $A$ representing the Poincar\'e dual of
$[C_0]+\cdots+[C_5]$. Since this sum has intersection number seven
with each $C_i$, blowing up with size $\epsilon$ gives each $D_i$
area $7-\epsilon$.

\subsection{The gluing}

The previous and next intersection points on $D_i$ are
$\alpha/2,\beta/2$ for even $i$ and in the opposite order for odd $i$.
After making the intersections orthogonal, use Moser's argument to
choose area preserving parametrizations $C\to D_i$ isotopic to the
original parametrizations relative to the two marked points.
Here $C$ is the flat torus of area $7-\epsilon$.

Take two copies of $U$ with the same symplectic form. We use the
following identifications.
\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}cccc@{}}
Map & Pieces & Copies & Map on the underlying tori\\
\hline
$f_0$ & $F_0\longrightarrow F_0$ & Opposite & $z\mapsto z+1/2$\\
$f_2$ & $F_2\longrightarrow F_2$ & Opposite & $z\mapsto z+1/2$\\
$x$ & $F_1\longrightarrow F_4$ & Opposite & $z\mapsto z+1/2$\\
$y$ & $F_3\longrightarrow F_5$ & Same & $z\mapsto -z$
\end{tabular}
\end{center}

At a marked point $p$ use the local coordinate $z-p$, except on
$D_5$, where we use $p-z$. All four maps preserve these local
coordinates.

Let $\phi$ and $\psi$ denote the normal and base angles near an
intersection point. Choose the product coordinate $\theta_i$ so that
\[
\theta_i=\phi+k\psi,
\]
where
\[
(k_{\rm prev},k_{\rm next})=
\begin{cases}
(0,1)&i=0,1,2,3,\\
(1,0)&i=4,5.
\end{cases}
\]
This is possible since $D_i^2=-1$. Lift all four maps by
\[
\theta'=-\theta.
\]

The two values of $k$ at any pair of identified boundary circles add
up to one. Thus the matrix for one step around a corner is
\[
T=\begin{pmatrix}0&1\\-1&-1\end{pmatrix}.
\]

Writing $ij$ for $D_i\cap D_j$ and suppressing the indices of the two
copies, the corner cycles are
\[
12\xrightarrow{x}45\xrightarrow{y^{-1}}23
\xrightarrow{f_2}12,
\]
\[
01\xrightarrow{x}34\xrightarrow{y}50
\xrightarrow{f_0}01.
\]
Each occurs twice. Since $T^3=I$, the corner condition is satisfied.
The three sectors fill a disk as in Section~\ref{sec:symplectic}.

Interchanging the two copies gives a symplectic involution. It acts
freely since the two translations have no fixed points and the corner
tori are interchanged in pairs. Let $X$ be the quotient.

\subsection{The topology of $X$}

The Euler characteristic of $Z$ is one and that of the hexagon is
$-6$. Thus
\[
e(X)=1-(-6)=7.
\]

Denote the meridians of the six tori by $\mu_i$. In first homology
we have
\[
\mu_{i-1}+\mu_{i+1}=\mu_i.
\]
On each of the bases of $F_0$ and $F_2$ take two parallel circles
interchanged by the translation and bounding an annulus containing
just the previous marked point. Identifying their lifts at
$\theta_i=0$ gives
\[
\mu_5=\mu_1=0.
\]
It follows that all six meridians vanish.

The map $H_1(U;\ZZ)\to H_1(X;\ZZ)$ factors through
\[
H_1(U;\ZZ)/\langle\mu_0,\ldots,\mu_5\rangle
\cong H_1(A;\ZZ)=\ZZ[\alpha]^2.
\]
The identifications $x$ and $y$ give the relations
\[
tV_1=tV_4,\qquad tV_3=-tV_5,\qquad t=1,\alpha,
\]
in $H_1(X;\ZZ)$. Since
\[
\det(V_1-V_4,V_3+V_5)=
\det\begin{pmatrix}\alpha&1\\-\beta&\alpha\end{pmatrix}
=\alpha^2+\beta=-1,
\]
the image of $H_1(U;\ZZ)$ in $H_1(X;\ZZ)$ is trivial.

We are left with four generators $f_0,f_2,x,y$. The two
self-identifications give
\[
2f_0=2f_2=0,
\]
and the two corner cycles give
\[
x+y+f_0=x-y+f_2=0.
\]
Consequently
\[
H_1(X;\ZZ)=\ZZ/4\oplus\ZZ/2.
\]
In particular $b_1(X)=0$ and $b_2(X)=5$.

There is a simple way to determine the signature. The real and
imaginary parts of $dz_1\wedge dz_2$ span a positive plane orthogonal
to all six curves. Denote by $L$ the pullback of the sum of the
original six curves. Then $L-7P$ is also orthogonal to all six curves
and to this positive plane, and
\[
(L-7P)^2=42-49=-7.
\]
By excision and duality these three classes are represented by cycles
in the interior of $U$. Their intersection numbers are unchanged in
$X$. Thus
\[
2\leq b_2^+(X)\leq4.
\]
Since $X$ is symplectic, $1-b_1+b_2^+$ is even. It follows that
\[
\boxed{b_2^+(X)=3,\qquad b_2^-(X)=2.}
\]

We claim that the double cover $\widetilde X$ has first Betti number
one. Since $b_1(X)=0$, any class in $H^1(\widetilde X;\QQ)$ restricts
to $h$ and $-h$ on the two copies of $U$. Suppose $h\ne 0$. Rescaling,
we may assume that $h$ is primitive integral. Modulo two the two
restrictions agree. The same argument as above shows that $h$
vanishes modulo two on all of $H_1(U;\ZZ)$, a contradiction.

We are left with two vertices, six edges and four triangles. The four
relations are independent over $\QQ$, since projecting onto the $x$
and $y$ coordinates gives
\[
x_+\pm y_-,\qquad x_-\pm y_+,
\]
where the subscripts indicate the copy of $U$ in which we start.
Thus $b_1(\widetilde X)=6-2+1-4=1$. In particular $X$ admits no complex
structure, since otherwise $X$ and its double cover would be K\"ahler.

\end{document}